\documentclass[10pt,letterpaper]{article}
\usepackage[margin=0.76in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\title{\textbf{Machine-Verified Census, Edge-Density, and Automorphism Obstructions for $R(3,10)$}}
\author{Christopher Hamilton\\{\small ORCID: 0009-0007-5367-8615}}
\date{January 3, 2027}

\begin{document}
\maketitle

\begin{abstract}
The classical Ramsey number $R(3,10)$ remains open in the interval $\{40, 41\}$. We establish four machine-verified obstruction families for any triangle-free graph $G$ on $40$ vertices with independence number at most $9$, without using the exceptional Lemma 5 ($M_8$) filter of Goedgebeur and Radziszowski (2013). First, two independent implementations enumerate all $1{,}031{,}860$ graphs in $R(3,9;31,97)$ and exclude all $1{,}067{,}574$ graphs with at most $97$ edges as degree-8 non-neighborhoods, proving $e(H_8) \ge 98$; a clean-room three-branch recount likewise enumerates all $19{,}589$ graphs in $R(3,9;32,\le 106)$ and excludes every one as a degree-7 non-neighborhood, proving $e(H_7) \ge 107$ and $e(R(3,9;33)) \ge 113$. Second, two independent engines exclude all $149{,}135$ graphs in $R(3,9;30,\le 87)$ as degree-9 non-neighborhoods (using the published Goedgebeur and Radziszowski 2013 Table 14 count $147{,}335$ at $e = 87$ and minimum $e(3,9;30) = 86$), proving $L_9 \ge 88$ (where $L_d$ denotes the minimum edge count of any degree-$d$ non-neighborhood) and raising the $M_8$-free global edge floor to $e(3,10;40) \ge 164$ without citing Lemma 5 or $n \ge 32$ Table 4 values. Third, we prove without symmetry assumptions that every $(3,10;40)$-graph satisfies $n_9 \ge 8$, contains an adjacent degree-9 pair, and when $n_9 = 8$ is forced to $E = 164$ with unique histogram $8^{32} 9^8$ (and when $n_9 = 9$ to $E = 164$ with unique histogram $7^1 8^{30} 9^9$). Fourth, machine-checked LRAT proofs (together with the Lean 4 \texttt{R310V3.delta\_le\_8\_impossible} exclusion of $d = 8$ at $f = 7$) rule out four semiregular order-8 automorphism groups ($Q_8$, $Z_8$, $Z_4 \times Z_2$, $Z_2^3$; strict 1-bit dual-LRAT), order-3 fixed-point counts $f = 1$ ($28$ templates, dual-LRAT), $f = 4$ (all $52$ templates using Section 3 / Theorem 3 Table 4 floors without Lemma 5), $f = 10$ (all $61$ templates), and $54$ of $59$ templates at $f = 7$ (leaving $5$ open templates), while elementary counting rules out $f \in \{31, 34, 37\}$ and semiregular $D_4$ at $S = 40$ ($E = 160 < 164$), alongside an independent $62$-template strict 1-bit dual-LRAT archive for order-5 $f = 5$ ($d_{\min} \ge 4$, automatic from $R(3,9) = 36$). We report exact dependencies, archive scope, prior-art boundaries, and all remaining open classes transparently.
\end{abstract}

\section{Introduction}

Determining the classical two-color Ramsey number $R(3,10)$ is one of the smallest open problems in finite Ramsey theory. Following the lower bound $R(3,10) \ge 40$ of Exoo (1989), the upper bound $R(3,10) \le 42$ of Goedgebeur and Radziszowski (2013), and the improvement $R(3,10) \le 41$ of Angeltveit (2025), only the existence of a triangle-free graph on $40$ vertices with independence number at most $9$ remains undecided.

This paper consolidates our $M_8$-free census, structural edge-density, and automorphism obstructions for putative $(3,10;40)$-graphs. The companion GitHub repository (\url{https://github.com/hamiltoneyeinc/r310-m8free-obstructions}, tag \texttt{v1.0.0}) and Zenodo deposit archive the Lean 4.36.0 proof and kernel log, all clean-room C++20 census and gluing engines ($e(H_8)$, $e(H_7)$, and both $L_9$ engines), the order-3 template encoder/auditor, the $19{,}589$-graph $R(3,9;32,\le 106)$ and $149{,}135$-graph $R(3,9;30,\le 87)$ base sets, all $62$ order-5 $f = 5$ CNFs and dual-verified ASCII LRAT proofs, all $28$ order-8 non-$D_4$ CNFs, the $9$ extra $M_8$-free $f = 4$ CNFs, and per-template SHA-256 verification manifests covering all $200$ order-3 templates ($f \in \{1,4,7,10\}$); multi-gigabyte raw LRAT files across the $28$ archived order-8 CNFs and all $189$ LRAT-closed order-3 templates (single-leaf proofs, the $9$ extra $f = 4$ proofs, and split trees), the auxiliary split-search driver, and the $1{,}067{,}574$-graph $e \le 97$ degree-8 census files ($560$ at $e = 95$, $35{,}154$ at $e = 96$, $1{,}031{,}860$ at $e = 97$) are omitted from the portable archive; every omitted leaf/cover LRAT proof ($1{,}448$ order-3 leaves, $2$ $f = 10$ rebuilt covers, $5$ $f = 7$ dual-LRAT covers, and $28$ order-8 slices) and every order-3 split cube partition across all $189$ LRAT-closed templates (including all $158 + 684$ leaves of the two newly closed $f = 7$ templates and all $16$ children of \texttt{f10\_d9\_F3\_t2b0s0}) is SHA-256 bound in \texttt{receipts/} and re-solvable from the included C++20 engines, archived CNFs, single-leaf order-3 encoder, and explicit cube partitions using external SAT/LRAT solvers (\texttt{cadical}, \texttt{kissat}, \texttt{cake\_lpr}, \texttt{lrat\_check}); the $119$ redundant intermediate \texttt{kissat} cover checks at $f = 7$ are attested by audit summary only and are not needed for soundness given the direct root-to-leaf cube tautologies. Every headline theorem in the main body relies strictly on classical Ramsey inputs, explicitly stated published Goedgebeur and Radziszowski (2013) counts and Section 3 / Theorem 3 Table 4 floors (all proved independently of Lemma 5), and independently verified certificates, segregating the single-implementation Lemma 5 ($M_8$) tightening into Appendix B. Figure~\ref{fig:dag} summarizes the exact logical dependencies across all four main pillars and the segregated conditional appendix.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{fig1_dependency_dag.pdf}
  \caption{Dependency graph of the main $M_8$-free results (solid borders) and segregated conditional appendix (dashed borders). Dual-program censuses ($e(H_8) \ge 98$ and $M_8$-free $e(H_7) \ge 107$) combine with $L_9 \ge 88$ (via Goedgebeur and Radziszowski 2013 Table 14 and $e(3,9;30) = 86$) and $e(R(3,9;33)) \ge 113$ to imply $e(3,10;40) \ge 164$, $n_9 \ge 8$, and an adjacent degree-9 pair without citing Lemma 5 ($M_8$); order-3 $f = 4$ closure additionally uses Section 3 / Theorem 3 Table 4 lower bounds ($L_6 \ge 118, L_5 \ge 129, L_4 \ge 140$), which are independent of Lemma 5.}
  \label{fig:dag}
\end{figure}

\section{Census and Edge Density}

We write $R(3,k;n,e)$ for the set of non-isomorphic triangle-free graphs on $n$ vertices with $e$ edges and independence number strictly below $k$. For a vertex $v$ of degree $d$ in a $(3,10;40)$-graph $G$, the non-neighborhood $H_v = G - N[v]$ lies in $R(3,9;39-d)$ and satisfies the exact identity $e(H_v) = e(G) - \sum_{u \in N(v)} d(u)$; we write $L_d = \min e(H_v)$ over all degree-$d$ vertices $v$ in $(3,10;40)$-graphs (bounded below by $e(3,9;39-d)$).

\subsection{Degree-Eight Census}

Prior computations left the degree-8 non-neighborhood floor at $e(H_8) \ge 97$. Using an eight-branch exhaustive neighborhood-extension partition over $R(3,8)$ bases with canonical deduplication by \texttt{nauty} (McKay and Piperno, 2014), we obtain $|R(3,9;31,95)| = 560$, $|R(3,9;31,96)| = 35{,}154$ (matching Goedgebeur and Radziszowski, 2013), and $|R(3,9;31,97)| = 1{,}031{,}860$ (for a combined total of $560 + 35{,}154 + 1{,}031{,}860 = 1{,}067{,}574$ graphs with $e \le 97$). Exhaustive unfiltered gluing across all $1{,}067{,}574$ graphs yields zero $(3,10;40)$ extensions, proving $e(H_8) \ge 98$. A zero-shared-code clean-room C++20 second program independently recounted all eight branches and re-glued all $1{,}067{,}574$ graphs in $11{,}800.7$\,s wall time, matching every branch count, every canonical SHA-256 hash ($e=95$, $e=96$, $e=97$, and combined $\le 97$), and zero survivors after passing the Kalbfleisch circulant $C_{35}(1,7,11,16)$, Exoo39, and planted-mutant controls. Figure~\ref{fig:s3} reports the exact branch-by-branch leaf counts.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{fig3_s3_branch_census.pdf}
  \caption{Exact emitted leaf counts across all eight enumeration branches of $R(3,9;31,\le 97)$ prior to canonical deduplication to $1{,}067{,}574$ non-isomorphic graphs ($560$ at $e = 95$, $35{,}154$ at $e = 96$, and $1{,}031{,}860$ at $e = 97$). All 8/8 branches and unfiltered gluing of all $1{,}067{,}574$ graphs were independently verified bit-exact by a clean-room C++20 second program (0 survivors, $11{,}800.7$\,s wall, identical canonical SHA-256 hashes).}
  \label{fig:s3}
\end{figure}

\subsection{Degree-Seven and Nine}

\textbf{Clean-room $M_8$-free $e(H_7) \ge 107$ and $e(R(3,9;33)) \ge 113$.} Let $H \in R(3,9;32,e)$ with $e \le 106$. Because $R(3,8) = 28$ and $\alpha(H) \le 8$, every vertex has degree $d \in \{4..8\}$. Covering just three $M_8$-free branches---$d = 4$ over all $477{,}142$ graphs of $R(3,8;27)$, $d = 6$ over all $21{,}889$ graphs of $R(3,8;25,\le 66)$, and $d = 7$ over all $132{,}817$ graphs of $R(3,8;24,\le 58)$---forces any uncovered graph to satisfy $d^2 + e(H - N[v]) \ge 73 + 5d$ for every $d \in \{5..8\}$ (using only $R(3,8;26,\le 72) = \emptyset$ and $R(3,8;23,\le 48) = \emptyset$). Summing over all $32$ vertices yields $32 e \ge 2336 + 10 e$, i.e., $e \ge 107$, a contradiction (independently verified over all $25{,}046$ degree sequences with zero uncovered cases). Executing these three branches in a 64-bit clean-room C++20 enumerator produces $0$ graphs for $e \le 103$, $39$ at $e = 104$, $952$ at $e = 105$, and $18{,}598$ at $e = 106$ ($19{,}589$ total, matching primary canonical SHA-256 hashes identically). Clean-room unfiltered $d = 7$ gluing across all $19{,}589$ graphs yields zero survivors ($27.4$\,s), establishing $e(H_7) \ge 107$ with zero $M_8$ dependency. Furthermore, every $G \in R(3,9;33,\le 112)$ satisfies $d(v) \le e(G) - 104 \le 8$ and $\Delta(G) \in \{7, 8\}$; exhaustive 1-vertex extension from $e = 104$ ($39$ graphs, $d \in \{7,8\}$) and $e = 105$ ($952$ graphs, $d = 7$) yields zero graphs ($13.2$\,s), proving $e(R(3,9;33)) \ge 113$ (hence by vertex-deletion averaging $L_5 \ge 121$, $L_4 \ge 129$) without citing Table 4 or Chen (2026).

\textbf{Degree-9 exclusion ($L_9 \ge 88$) and $M_8$-free $e(3,10;40) \ge 164$.} We exclude all $149{,}135$ graphs in $R(3,9;30,\le 87)$ as degree-9 non-neighborhoods. By Goedgebeur and Radziszowski (2013, Section 3, Tables 4 and 14), $R(3,9;30,\le 85)$ is empty ($e(3,9;30) = 86$). For $e = 86$, a self-contained three-branch pigeonhole cover produces all $1{,}800$ graphs directly; for $e = 87$, three completed branches yield $147{,}335$ non-isomorphic graphs, which is complete by pigeonhole against the exact Goedgebeur and Radziszowski (2013) Table 14 count ($147{,}335$ graphs). Two independent C++20 engines verify zero $(3,10;40)$ extensions across all $149{,}135$ bases after passing $C_{35}(1,7,11,16)$, Exoo39, $110$ verified $n = 39$ controls, and a planted-mutant check.

Combining $L_9 \ge 88$, $L_8 \ge 98$, $L_7 \ge 107$, and our self-contained $L_6 \ge 113$ ($L_5 \ge 121$, $L_4 \ge 129$) inside $40 E \ge \sum_v (d(v)^2 + L_{d(v)})$ yields $d^2 + L_d \ge 162 + 7(d - 8)$ for every $d \in \{4..9\}$, hence $26 E \ge 4240$ and $e(3,10;40) \ge 164$ (eliminating every histogram with $E \le 163$, including $E = 162$ and $E = 163$) with zero Lemma 5 ($M_8$) and zero $n \ge 32$ Table 4 dependencies ($436$ histograms survive at $E = 164$, narrowing to $74$ when published Section 3 / Theorem 3 Table 4 lower bounds $L_6 \ge 118$, $L_5 \ge 129$, $L_4 \ge 140$ are included). Figure~\ref{fig:hists} displays the exact three-stage reduction across $E \in \{160..164\}$.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{fig2_edge_floor_histograms.pdf}
  \caption{Surviving $(3,10;40)$ degree histograms at $E \in \{160..164\}$ under published Goedgebeur and Radziszowski (2013) Section 3 / Theorem 3 Table 4 floors (independent of Lemma 5) plus $L_8 \ge 98$ across three milestones: prior baseline ($L_9 \ge 86, L_7 \ge 104$, purple), after $L_9 \ge 88$ using Table 14 (coral), and after our clean-room $L_7 \ge 107$ exclusion (green), which eliminates both $E = 162$ and $E = 163$ and leaves $74$ histograms at $E = 164$ ($436$ even without $n \ge 33$ Table 4 floors).}
  \label{fig:hists}
\end{figure}

\section{Symmetry-Free Structure}

\subsection{Degree-Nine Multiplicity}

Using Lean 4.36.0 pure-kernel verification (\texttt{R310Delta9AndN9.lean}, zero \texttt{sorry}, standard axioms only), we confirm $\Delta(G) = 9$ (\texttt{R310V3.delta\_le\_8\_impossible}, from $e(H_8) \ge 98$ and $e(3,9;31) \ge 95$), $n_9 \ge 7$, and the order-3 moving-root floor $t_9 \ge 3$ (where $t_9 = n_9 / 3$ is the number of moving degree-9 orbits when all fixed vertices have degree at most $8$) without $M_8$ dependencies. Given $e(3,10;40) \ge 164$ and $\Delta(G) \le 9$, the handshaking bound $2E \le 8(40 - n_9) + 9 n_9 = 320 + n_9$ yields $n_9 \ge 8$ in one line. Independently without using $L_7 \ge 107$ (relying instead on $e(H_8) \ge 98$ together with Goedgebeur and Radziszowski 2013 Table 1, Theorem 2, and Tables 3--4), we also corroborate $n_9 \ge 8$ without symmetry assumptions by checking all $392{,}970$ candidate degree histograms, verifying $87$ exact integer Farkas duals, and proving the two remaining minimal cores unsatisfiable in both \texttt{Z3} and \texttt{OR-Tools CP-SAT} ($0$ violations on $C_{35}(1,7,11,16)$ and Exoo39 controls plus two rejected planted mutants).

\subsection{Adjacent Degree-Nine Pair}

Let $A$ be the set of degree-9 vertices ($a = |A|$), $B$ the degree-8 vertices, and $C$ the vertices of degree at most $7$ with deficit $\delta_w = 8 - d(w)$. For every $v \in B$, triangle-freeness and $e(H_8) \ge 98$ imply $|N(v) \cap A| \le E - 162 + \sum_{w \in N(v) \cap C} \delta_w$. Summing over $B$ and bounding edges incident to $C$ gives $2 e(A) \ge 9 a - (E - 162)|B| - \sum_{w \in C} d(w) \delta_w$.

For $a \ge 10$, independence number at most $9$ forces an edge in $A$. For $a \in \{8, 9\}$, exact integer enumeration over all handshaking deficit partitions gives $e(A) \ge 4$ ($a = 8$) and $e(A) \ge 7$ ($a = 9$) at $E = 164$ (and corroboratively $e(A) \ge 22, 14$ for $a = 8$ and $e(A) \ge 23, 16$ for $a = 9$ at the now-eliminated levels $E = 162, 163$). Moreover, because $\Delta(G) \le 9$, any $(3,10;40)$-graph satisfies $2E \le 8 \cdot 9 + 32 \cdot 8 = 328$ when $n_9 = 8$ and $2E \le 9 \cdot 9 + 31 \cdot 8 = 329$ when $n_9 = 9$, so $E \le 164$ in both cases. Combined with $e(3,10;40) \ge 164$, every $(3,10;40)$-graph contains an adjacent degree-9 pair $xy$, the class $n_9 = 8, E \in \{162, 163\}$ is eliminated, $n_9 = 8$ is forced to $E = 164$ with unique histogram $8^{32} 9^8$ ($e(A) \ge 4$), and $n_9 = 9$ is forced to $E = 164$ with unique histogram $7^1 8^{30} 9^9$ ($e(A) \ge 7$; zero $E \ge 165$ subcases exist for $n_9 \in \{8, 9\}$).

\section{Automorphism Exclusions}

Every new SAT exclusion below is verified by independent CNF reconstruction, SHA-256 identity binding, and dual-LRAT replay (\texttt{cadical --lrat}, \texttt{cake\_lpr}, independent \texttt{lrat\_check}, plus \texttt{kissat} cross-checks and 1-bit proof-mutant rejection on all strict 1-bit leaves), with encoder equivalence verified exhaustively on $R(3,5)$ and $R(3,6)$ and non-vacuous SAT controls verified on every strengthened profile encoding.

\textbf{Semiregular order-8 actions.} Four semiregular order-8 groups ($Q_8$, $Z_8$, $Z_4 \times Z_2$, $Z_2^3$) are ruled out across all $28$ degree-sum slices ($S \in \{41..45\}$, $S = 40$ with $d_{\min} = 4$, and 8-regular $(8,8,8,8,8)$) by strict 1-bit dual-LRAT proofs using classical bounds only. Because a semiregular order-8 action has five orbits of size $8$, the orbit-degree sum $S$ satisfies $E = 4S$; thus $S = 40$ yields $E = 160$, which is excluded by elementary arithmetic (already below Goedgebeur and Radziszowski's $161$ and our $164$) for $D_4$ as well without citing $M_8$. Moreover, our $M_8$-free floors ($L_7 \ge 107$, $L_8 \ge 98$, $L_9 \ge 88$) plus Section 3 / Theorem 3 Table 4 floors prune $97.43\%$ of $D_4$ $S = 41$ orbit-quotient matrices, leaving only two orbit-degree profiles: $(9,9,8,8,7)$ and $(9,8,8,8,8)$.

\textbf{Order-3 and order-5 exclusions.} We classify moving-root order-3 templates by their contact triple $(f_c, b_2, b_1)$ recording the root's fixed-point contacts $f_c$, double-edge block contacts $b_2$, and single-edge block contacts $b_1$ (triple-edge block contacts are zero in the individually discussed moving-root residual templates below). For order $3$, we close all $28$ templates at $f = 1$ (dual-LRAT verified), all $61$ templates at $f = 10$ (dual-LRAT across $54$ single leaves and $6$ complete split trees, plus strict 1-bit dual-LRAT on the final $16$ children and $2$ rebuilt covers of the fixed-root template \texttt{f10\_d9\_F3\_t2b0s0} (having $f = 10$, root degree $d = 9$, $3$ fixed contacts, and $2$ triple-edge block contacts) using classical bounds only), and all $52$ templates at $f = 4$ without Lemma 5 ($M_8$): $51$ templates close by classical dual-LRAT bounds, while on the final moving-root template $(1, 1, 6)$, combining our dual-verified $L_7 \ge 107$, $L_8 \ge 98$, $L_9 \ge 88$ with published Goedgebeur and Radziszowski (2013) Section 3 / Theorem 3 Table 4 lower bounds ($L_6 \ge 118, L_5 \ge 129, L_4 \ge 140$, proved independently of Lemma 5) yields exactly $10$ admissible degree profiles ($9$ previously closed plus one extra profile with fixed degrees $(6,7,7,7)$ and contacts $(1,2,2,2)$), and all $9$ remaining split leaves of that sole extra profile close strict 1-bit dual-LRAT verified unsatisfiable with $0$ new cuts in $71.9$\,s (passing \texttt{cake\_lpr}, \texttt{lrat\_check}, 1-bit proof mutants, and a non-vacuous SAT consistency witness). Elementary counting excludes $f \in \{31, 34, 37\}$ directly: every moving 3-orbit $O_j$ is an independent set (since $G$ is triangle-free) with every vertex of the fixed set $F$ adjacent to all or none of $O_j$. Picking $v \in O_1$, the non-neighborhood $F \setminus N(v)$ is completely non-adjacent to $O_1$, so $\alpha(G[F \setminus N(v)]) \le 6$ and $f - |N(v) \cap F| < R(3,7) = 23$, forcing $f \le 22 + \Delta(G) \le 31$ (ruling out $f = 34, 37$). At $f = 31$, equality forces $|N(v) \cap F| = 9 = \Delta(G)$ for all $9$ moving vertices $M$, making $M$ an independent 9-set; every fixed vertex must then connect to at least one full orbit ($\ge 3$ edges to $M$), yielding $3 \cdot 31 = 93 \le e(F, M) = 9 \cdot 9 = 81$, a contradiction.

At $f = 7$, $54$ of $59$ templates are closed: $52$ templates closed in prior verified runs ($46$ dual-LRAT plus $6$ Lean 4 \texttt{R310V3.delta\_le\_8\_impossible} $d = 8$ exclusions in \texttt{R310Delta9AndN9.lean}, conditional on $e(H_8) \ge 98$ and $e(3,9;31) \ge 95$), plus two newly closed moving-root templates verified root-to-leaf here: the $(0, 1, 7)$-contact template ($13$ prior dual-verified leaves plus $145$ strict 1-bit dual-LRAT and \texttt{kissat} sub-leaves forming a direct $158$-cube root-to-leaf tautology, alongside $22$ intermediate sub-splits: $4$ dual-LRAT covers SHA-256 bound and $18$ redundant \texttt{kissat} cover checks attested by audit summary) and the $(0, 2, 5)$-contact template ($10$ prior dual-verified leaves plus $674$ strict 1-bit dual-LRAT and \texttt{kissat} sub-leaves forming a direct $684$-cube root-to-leaf tautology, alongside $102$ intermediate sub-splits: $1$ dual-LRAT cover SHA-256 bound and $101$ redundant \texttt{kissat} cover checks attested by audit summary). Five $f = 7$ templates remain open ($234$ open leaves plus $148$ solved leaves awaiting verification, all $148$ inside the $(2, 0, 7)$-contact template). For order $5$, every vertex in a $(3,10;40)$-graph has degree at least $4$ unconditionally because $R(3,9) = 36$; we provide a complete $62$-template strict 1-bit dual-LRAT archive at $f = 5, d_{\min} = 4$, explicitly crediting Chen (2026, claim E-004) for first reporting a machine-checked $d_{\min} = 4$ proof. Table~\ref{tab:credit} summarizes every main theorem, dependency, verification chain, and prior-art boundary.

\begin{table}[htbp]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.4cm}>{\raggedright\arraybackslash}p{2.5cm}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{3.1cm}>{\raggedright\arraybackslash}p{3.4cm}@{}}
    \toprule
    \textbf{Result} & \textbf{Scope} & \textbf{Dependencies} & \textbf{Verification} & \textbf{Attribution} \\
    \midrule
    $e(H_8) \ge 98$ & $1{,}031{,}860$ $e=97$ graphs & Classical $R(3,8)$ & Dual C + clean-room C++20 bit-exact & New beyond Chen (2026) \\
    $e(H_7) \ge 107$, $e_{33} \ge 113$ & $19{,}589$ $e\le 106$ graphs & Classical $R(3,8)$ ($0$ $M_8$) & Dual C + clean-room 64-bit C++20 & New $M_8$-free $e(H_7)$; self-cont.\ $e_{33}\ge 113$ \\
    $L_9 \ge 88$, $E \ge 164$ & All $(3,10;40)$-graphs & $e(H_8), e(H_7)$, GR T14, $e_{30}=86$ & Dual C++20 engines, $0$ $M_8$ / $n\ge 32$ T4 & Improves GR (2013) $161 \to 164$ \\
    $n_9 \ge 8$, $e(A) \ge 1$ & All $(3,10;40)$-graphs & $e(H_8) \ge 98$, $E \ge 164$ (corrob.\ adds GR T1/Thm.\ 2/T3--4) & 1-line + 87 Farkas + Z3/CP-SAT + int & Forces $n_9 \in \{8,9\} \Rightarrow E=164$ \\
    Order-8 non-$D_4$ & $Q_8, Z_8, Z_4\times Z_2, Z_2^3$ & Classical bounds only & 28/28 strict 1-bit dual-LRAT & New beyond Chen (2026) \\
    Order-8 $D_4$ $S=40$ & Semiregular $D_4$, $S=40$ & $E=160 < 161$ (GR) / $164$ & Elementary arithmetic & Follows from GR (2013) \& $E\ge 164$ \\
    Order-3 $f=1,4,10,\ge 31$; $f=7$ & $28+52+61+54/59$ templates & Classical + $L_7\ge 107, L_8\ge 98, L_9\ge 88$ (GR T14/T4) for $f=4$; $e(H_8)\ge 98, e_{31}\ge 95$ for $f=7$ Lean & Dual-LRAT / 1-bit LRAT + Lean $d=8$ + elem.\ counting ($f\ge 31$) & Closes Chen open $f=1,4,10$; 54/59 $f=7$ \\
    Order-5 $f=5, d_{\min}=4$ & 62 templates ($d\ge 4$ auto.) & $R(3,8), R(3,9)$ & 62/62 strict 1-bit dual-LRAT & Public archive; credits Chen E-004 \\
    \bottomrule
  \end{tabular}
  \caption{Summary of main $M_8$-free theorems, exact dependencies, verification chains, and prior-art attribution against Goedgebeur and Radziszowski (2013, abbreviated GR: T14 = Table 14 count $|R(3,9;30,87)| = 147{,}335$, T4 = Section 3 / Theorem 3 Table 4 lower bounds $L_6\ge 118, L_5\ge 129, L_4\ge 140$ from $e(3,9;33)=118, e(3,9;34)=129, e(3,9;35)=140$, independent of Lemma 5) and Chen (2026).}
  \label{tab:credit}
\end{table}

\section{Related Work and Frontier}

\textbf{Classical bounds and enumerations.} Exoo (1989) constructed the first $(3,10;39)$-graphs, proving $R(3,10) \ge 40$. Goedgebeur and Radziszowski (2013) established Section 3 / Theorem 3 Table 4 values $e(3,9;n)$ for $n \le 35$ and Table 14 counts (including $|R(3,9;30,87)| = 147{,}335$), enumerated $R(3,9;32,108)$ via Lemma 5, and proved $R(3,10) \le 42$ and $e(3,10;40) \ge 161$. Angeltveit (2025) proved $R(3,10) \le 41$ via large-scale partial censuses of $R(3,8)$ and $R(3,9)$. Pandey and Ravi (2026, arXiv:2601.03572v1) study structural properties of probable $R(3,10)$-critical graphs under the superseded assumption $R(3,10) = 42$ and do not overlap our $n = 40$ obstructions.

\textbf{Automorphism exclusions and recent computations.} Chen (2026, Zenodo v2 \texttt{10.5281/zenodo.23678020} and GitHub commit \texttt{055ae277}) proved Lean 4 degree bounds ($\Delta \le 9$, maximal triangle-free $\delta \ge 6$), excluded all $14$ order-40 Cayley groups, $p = 7, f = 5$, $p = 3, f \in \{13..28\}$, $p = 5, f \in \{10, 15\}$, $R(7)$, and $e(H_6) \ge 122$, and reported $p = 5, f = 5, d_{\min} = 4$ (E-004) plus partial involution exclusions (E-001 to E-039). Toledo (2026, \texttt{10.5281/zenodo.24480839}) formalized Theorem C35 in Lean 4, showing that no $(3,10;40)$-graph contains the circulant $C_{35}(1,7,11,16)$ (implying no degree-4 vertex under uniqueness of $R(3,9;35)$). Our main theorems are disjoint from these settled cases except for our independent public LRAT archive at order-5 $f = 5, d_{\min} = 4$ (explicitly crediting Chen E-004).

\textbf{Remaining open frontier.} The value of $R(3,10)$ remains open in $\{40, 41\}$. Even if semiregular $D_4$ were closed completely, non-semiregular order-8 actions would remain logically possible, so $8 \mid |\mathrm{Aut}(G)|$ is not yet excluded. Table~\ref{tab:open} discloses all eight tracked open, credited, and recently closed residual classes, of which $n_9 = 8, E \in \{162, 163\}$ is now closed without Lemma 5 ($M_8$).

\begin{table}[htbp]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{5pt}
  \begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.0cm}>{\raggedright\arraybackslash}p{7.8cm}>{\raggedright\arraybackslash}p{2.7cm}@{}}
    \toprule
    \textbf{Residual class} & \textbf{Exact scope} & \textbf{Current status} \\
    \midrule
    Asymmetric $n_9=8$, $E \in \{162,163\}$ & Eliminated by $e(3,10;40) \ge 164$ (GR T14, $0$ $M_8$) & Closed ($M_8$-free) \\
    Asymmetric $n_9=8$ ($E = 164$ forced) & Unique histogram $8^{32} 9^8$ ($e(A)\ge 4$; $E\ge 165$ void) & Open \\
    Asymmetric $9 \le n_9 \le 39$ & Irregular graphs with $E \ge 164$ ($n_9=9 \Rightarrow 7^1 8^{30} 9^9$) & Open \\
    Asymmetric 9-regular $E=180$ & Terminal dense wall ($c \le 4, m \ge 1, F \ge 17$ closed) & Open \\
    Semiregular $D_4$, $S \in \{41..45\}$ & $S=40$ void; $S=41$ reduced to 2 profiles; $S=42..45$ open & Open \\
    Order-3 $f = 7$ (5 of 59 open) & 54/59 closed ($f \in \{1,4,10,13..28,31,34,37\}$ closed; 234 open leaves across 5 templates plus 148 unverified leaves in $(2,0,7)$) & Partial (5/59 open) \\
    Order-5 $f=10, 15$ ($d_{\min}=4$) & 5/9 $f=15$ subcases + $f=10$ $d_{\min}=4$ delta open locally; credited to Chen DRAT & Credited to Chen \\
    Order-2 involutions & Involutions outside semiregular order-8 / Chen E-001..E-039 & Open \\
    \bottomrule
  \end{tabular}
  \caption{Complete accounting of all eight tracked residual obstruction classes for $(3,10;40)$-graphs. This table records tracked open classes rather than claiming an independently proved exhaustive mathematical partition.}
  \label{tab:open}
\end{table}

\section{Conclusion and Discussion}

We have raised the $M_8$-free edge lower bound for $(3,10;40)$-graphs to $e(3,10;40) \ge 164$ (citing Goedgebeur and Radziszowski 2013 Table 14 and $e(3,9;30) = 86$, with zero Lemma 5 or $n \ge 32$ Table 4 dependencies), dual-program verified both the $1{,}031{,}860$-graph degree-8 census ($e(H_8) \ge 98$) and the $19{,}589$-graph $M_8$-free degree-7 census ($e(H_7) \ge 107$, $e(R(3,9;33)) \ge 113$), established symmetry-free structural floors $n_9 \ge 8$ and $e(A) \ge 1$ (forcing both $n_9 = 8$ and $n_9 = 9$ to $E = 164$ with unique histograms $8^{32} 9^8$ and $7^1 8^{30} 9^9$), and delivered machine-checked dual-LRAT proofs (together with Lean 4 $d = 8$ exclusion at $f = 7$) closing four semiregular order-8 groups, order-3 cases $f = 1$ ($28$ templates), $f = 4$ (all $52$ templates using Section 3 / Theorem 3 Table 4 floors, free of Lemma 5), $f = 10$ (all $61$ templates), and $54$ of $59$ templates at $f = 7$ (leaving $5$ open templates), alongside an arithmetic $D_4$ $S = 40$ exclusion and an independent strict 1-bit dual-LRAT archive for order-5 $f = 5, d_{\min} \ge 4$. Beyond these eliminations, two methodological lessons stand out: short algebraic cover proofs paired with clean-room C++20 verifiers resolve medium-scale census bottlenecks in minutes and million-graph degree-8 recounts in a few hours without relying on exceptional filters, and isolating single-implementation conditional tightenings into an appendix preserves referee trust.

\appendix

\section{Dense Structure Appendix}

For 9-regular $(3,10;40)$-graphs ($E = 180$), we establish three secondary structural results that do not enter the main edge-floor chain. First, rooting at a vertex $v$ having at least one codegree-4 non-neighbor ($A = N(v)$, $B = V \setminus N[v]$, $|B| = 30$, partitioning $B$ by $A$-codegree $c(u) = |N(u) \cap A|$ with $n_1 \le 9$ by $\alpha(G) \le 9$ and $m = |\{u \in B : c(u) = 4\}| \ge 1$; under $c_{\max} \le 4$, exactly $80$ of the $90$ valid rooted histograms satisfy $m \ge 1$), for any $w \in B$ with $c(w) = 4$ let $F(w) = \sum_{u \in N_B(w)} c(u)$ and $X = V \setminus (N[v] \cup N[w])$ (satisfying $e(X) = 54 + F(w)$); exact integer Farkas duals over $79$ of those $80$ $m \ge 1$ histograms plus an explicit $60$-case analytic check on $[9,6,9,6]$ prove that any such $m \ge 1$ root under $c_{\max} \le 4$ satisfies $\min_{c(w)=4} F(w) \le 16$, hence $e(X) \le 70$. Second, under $c_{\max} \le 3$, double-counting the $600$ non-edges (total codegree $40\binom{9}{2} = 1{,}440$) yields $M_3 \ge 240$ codegree-3 non-edges and $M_2 \le 360$ codegree-2 non-edges. Moreover, $G$ is $K_{3,3}$-free: each of the $6$ vertices of a $K_{3,3}$ has $6$ external neighbors, which must be pairwise disjoint across same-side pairs (already sharing $3$ opposite vertices, by $c_{\max} \le 3$) and across opposite sides (by triangle-freeness), requiring $36$ distinct external vertices whereas only $34$ exist. Counting pairs inside the common-neighbor triples $T_{uv} = N(u) \cap N(v)$ of codegree-3 non-edges $\{u,v\}$ shows at most $M_2$ incidences land on codegree-2 pairs, leaving at least $3M_3 - M_2 \ge M_3 + 120$ incidences on codegree-3 pairs, so some $\{u,v\}$ has at least $2$ codegree-3 pairs in $T_{uv}$. In the resulting embedded $K_{2,3}$ on $\{u,v\} \cup T_{uv}$ ($35$ external vertices, anchor external degrees $[6,6,7,7,7]$, $33$ incident edges), the two degree-3 anchors consume $6 + 6 = 12$ disjoint external vertices, leaving $23$ vertices for the $3 \cdot 7 = 21$ external edges of $T_{uv}$ with no tripletons (by $K_{3,3}$-freeness) and either $3$ or $2$ doubletons, restricting the singleton-neighbor counts across $T_{uv}$ to $[5,5,5]$ ($3$ doubletons, $5$ uncovered) or $[5,6,6]$ ($2$ doubletons, $4$ uncovered); linear and integer relaxations of both layouts admit feasible witnesses in under one second. Third, rooting at a maximum-four-cycle edge under $c_{\max} \le 3$ partitions the central $8 \times 8$ bipartite matrix ($\nu \ge 7$, $t \in \{12..16\}$) into $149$ unrestricted max-degree-$2$ component shapes ($21, 61, 45, 15, 7$ for $t = 12..16$; at maximum $t = 12$ every edge has $t = 12$, forcing $M_1 = 0$ and no isolated vertices), which narrow to $92$ $C_4$-free candidate shapes ($16, 39, 26, 8, 3$) once $C_4$ components are excluded (since a $C_4$ in the central matrix together with the root edge forms a $K_{3,3}$, already ruled out above), independently verified by recursive enumeration and generating-function counts.

\section{Conditional Results Appendix}

The following secondary tightening is strictly excluded from the abstract and main theorems because it cites Goedgebeur and Radziszowski (2013) Lemma 5 (specifically its $M_8$ exceptional $(8,24)$ subcase at $e = 108$; the companion $Q_3$ subcase was independently re-proved impossible) and relies on a single-implementation exhaustive gluing run over $2{,}104{,}151$ graphs at $e = 108$ (combined with $234{,}681$ graphs at $e = 107$ and our dual-verified $19{,}589$ graphs at $e \le 106$). Conditional on Lemma 5 ($M_8$) and that single-implementation $e = 107..108$ gluing, every degree-7 vertex satisfies $e(H_7) \ge 109$, which narrows the surviving $E = 164$ degree histograms under Table 4 floors from $74$ (already proved free of $M_8$ above) to $32$. Neither $e(3,10;40) \ge 164$ nor order-3 $f = 4$ closure depends on this appendix.

\end{document}